\documentclass[12pt,b5paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools}
\usepackage[b5paper,textwidth=125mm,textheight=190mm,centering,headheight=17pt,headsep=6mm,footskip=10mm]{geometry}
\usepackage{microtype,xcolor,fancyhdr,booktabs}
\usepackage{hyperref}
\definecolor{navy}{RGB}{22,48,73}
\definecolor{sea}{RGB}{0,93,89}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=sea,urlcolor=sea,bookmarksnumbered=true,
pdftitle={One-batch search for permutation code equivalence and structured tensor isomorphism},pdfauthor={},pdfcreator={LaTeX}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}

\newcommand{\F}{\mathbb F}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\Hom}{\mathrm{Hom}}

\newcommand{\rad}{\mathrm{rad}}

\newcommand{\PCE}{\mathsf{PCE}}
\newcommand{\TI}{\mathsf{TI}}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\noindent{\small\color{sea}\textsc{Computational group theory \enspace / \enspace Isomorphism}}
\par\smallskip\noindent{\color{sea}\rule{\linewidth}{.8pt}}
\begin{flushleft}
\LARGE\bfseries\color{navy}
One-batch search for permutation code equivalence and structured tensor isomorphism
\end{flushleft}
\noindent\textbf{Abstract.}
Given two linear codes over an explicitly represented finite field, can one find a coordinate permutation taking one to the other if every decision query has to be chosen in advance?
Using Kaled's orbit correspondence proposition as a preprint input, we obtain a deterministic polynomial-time reduction with this restriction.
The output includes generators on both sides, the number of permutations and the least permutation when one exists.
Queries preserve the field and code dimension and have at most quadratic length. The number of queries has a very large constant exponent.

We combine the permutation group argument with subspace transport in solvable linear groups.
We give two implementations, one using Luks's theorem in arbitrary characteristic, the other by a direct descent in bounded characteristic.
For tensors we recover comparisons with prescribed determinant product when two slots have spanning sets or generating operator sets, and under a projectivity hypothesis with only one such slot.
For counting under simultaneous monomial determinant equations we remove the cube condition. An algebra calculation handles arbitrary field extensions without splitting the center.
The tensor reductions require the indicated data to be marked or intrinsically recoverable.
\clearpage
\tableofcontents
\section{Results and dependencies}
Let $k=\F_q$ be presented by an irreducible polynomial over its prime field $\F_p$. Equivalent coordinate presentations with supplied arithmetic and prime-field bases work just as well.
Two linear codes $C,C'\le k^m$ are permutation equivalent when a bijection of coordinates carries $C$ onto $C'$. Write $\PCE$ for the decision problem. All row spaces are specified by matrices, with no restriction on the generating rows. We use the action $\pi e_i=e_{\pi(i)}$ on column vectors.

The oracle in this paper returns a single bit for a pair of objects.
A \emph{batch} consists of a list computed in deterministic polynomial time from the input alone. A deterministic polynomial-time computation may use all the answer bits together. In particular it can choose subgroups, generators and linear equations adaptively during that computation. It cannot ask any further questions of the oracle. All time statements are bit bounds. The degrees of the polynomials are independent of $p$ unless an explicit dependence on its value is displayed.

\begin{thm}[Code comparisons]\label{thm:code}
Assume Proposition~2 of Kaled \cite{Kaled}.
One batch of $\PCE$ queries suffices to do the following.
\begin{enumerate}
\item Compute generating permutations of $\Aut(C)$ and $\Aut(C')$, including on negative instances.
\item Decide equivalence, count the coordinate permutations carrying $C$ to $C'$ and, when the count is positive, compute their lexicographically first member.
\item Give a representation from which arbitrary later point prescriptions can be imposed in polynomial time, including their exact conditional counts.
\end{enumerate}
For equal lengths $m\ge 1$ the number of queries is $O(m^{2b+5})$ with $b=1520$. Queries have length at most $2m^2$ and preserve the field and dimension of the queried codes. Cross-queries on unequal dimensions can be omitted.
\end{thm}

There is a significant trade-off. The search algorithm of Biasse, Micheli, Prada and Waitkevich \cite[Thm.~1 and Alg.~1]{BMPW} uses at most $m^2$ decisions. It keeps choices from successful trials in later calls. We remove the dependence between the queries at a substantial cost in their number. The reduction does not bound the depth of all local computation by a polylogarithm.

\subsection{The tensor statements}

A tensor will mean a trilinear form with three ordered, independently based arguments. An ordinary comparison is an invertible triple with
\[
 T'(g_1x,g_2y,g_3z)=T(x,y,z).
\]
The oracle $\TI$ asks for existence of such a triple, with no colors, point conditions or determinants prescribed. We call
\[
                 Z=\det g_1\det g_2\det g_3
\]
the determinant product, computed in the supplied bases. The following list specifies the side information in our reductions. Its total explicit length is charged to the input. Colors are allowed. Sets consist of distinct elements, and are to be matched bijectively.
\begin{enumerate}
\item[(V)] Two slots have spanning sets of vectors.
\item[(O)] Two slots have sets of endomorphisms generating the entire unital endomorphism algebras. The comparison acts on operators by conjugation.
\item[(L)] Write the tensor as a linear pencil $A:V\to\Hom(X,Y)$ with $\dim X=\dim Y$. A spanning set in $V$ contains a label $v_0$ giving an invertible slice. With $L=A(v_0)$, let
\[
                  D=k\langle L^{-1}A(v):v\in V\rangle
                  \ \subseteq\End(X)
\]
be the unital algebra generated by the indicated maps. The natural left $D$-module $X$ is projective.
\item[(P)] On $V$ there is a generating operator set as in (O) and a set of lines, at least one giving invertible slices. The same projectivity hypothesis holds after choosing a nonzero label on such a line.
\end{enumerate}
For (L) and (P) the tests are imposed on both sides. The choice of the invertible label does not affect $D$.
The third trilinear argument of a pencil is $Y^*$. Accordingly for the comparison $hA(v)=A'(fv)g$ the product is $\det f\det g/\det h$.

\begin{thm}[Tensor comparisons]\label{thm:tensor}
Use the same preprint input as in Theorem~\ref{thm:code}.
In (V) and (L), and on equal-sided cubes in (O) and (P), one batch of ordinary $\TI$ decisions suffices to find a comparison when possible and count all comparisons with any given nonzero determinant product. In (V) one can instead prescribe the three determinants individually. The bounds are uniform in $\log q$.
\end{thm}

For counting, Theorem~\ref{thm:joint} below permits arbitrary lists of monomial equations in the three determinants, and removes the equal-side condition in (O) and (P). The additional data needed are extracted from the same batch. In particular the special-linear count is available even when the common side of a cube divides $q-1$.

If marks are computed intrinsically from ordinary inputs in polynomial time, meaning that all comparisons carry the marks as required, the same statement applies to the original unmarked objects. Otherwise the comparisons being counted are required to respect the supplied extra data.
These are sufficient conditions, with no assertion that arbitrary input tensors admit them.

\subsection{What the proofs use}

The nonadaptive conclusions have two central external inputs. The first is the group-theoretic statement in \cite[Prop.~2]{Kaled}. This is a recent preprint using the classification of finite simple groups. We take its proposition as a hypothesis and do not claim an independent verification of its proof. The second input for the field-uniform bound is the solvable matrix group algorithm of Luks \cite[Thm.~3.2(7)]{Luks92}. We derive the precise coset version by a doubling construction. We also provide a direct proof for the permutation group setting with running time polynomial in $p$ and the input length. This alternative clarifies how to avoid enumerating an exponent or a full splitting field for the group.

Other ingredients are deterministic permutation group operations, module isomorphism over finite fields and an encoding of linked partitions of tensors. The mathematical work after learning a solvable coset consists in expressing actual compatibility inside it. For example, a permutation of a set generating a matrix algebra may fail to preserve linear relations among words. It can even give an algebra isomorphism without giving an isomorphism of the two represented modules. We impose both conditions before counting any lifts.

\section{Related work}

\subsection{Decision, search and rounds}

The distinction between recovering an isomorphism and deciding that one exists goes back to classical work on graph isomorphism. Mathon's comparison of counting and decision \cite{Mathon} uses polynomial-time oracle reductions. In the context of program checking, Blum and Kannan \cite{BK} distinguish testing a proposed answer on one input from verifying a program on all inputs. Fortnow, Kannan and Mahaney \cite{FKM} treated nonadaptive checking for graph rigidity. Arvind, Beigel and Lozano \cite{ABL} discussed nonadaptive access and modular graph automorphism. The relevant resource is the information available when the next query is constructed.

Kaled \cite{Kaled} studies the stronger task of recovering both groups and a least isomorphism of graphs in one round. We use his exact arity bound, his descent through point stabilizers and the fact that only one genuine representative has to survive a group-theoretic construction. Graph adjacency can be imposed by string transport. For a linear code a literal string indexed by all its words would introduce a dependence on its cardinality. We instead impose one subspace constraint. For the tensor applications even the space on which a constraint lives may need to be constructed after preceding constraints have been imposed.

\subsection{Codes}

Petrank and Roth \cite{PR} give a reduction of graph isomorphism to code equivalence and study the complexity of the latter decision problem. Thus merely invoking the graph search algorithm as a black box would require a reduction in the opposite direction with witness information. A useful special case is known. Bardet, Otmani and Saeed-Taha \cite{BOS} reduce comparison of codes with trivial hull to graph isomorphism. If $G$ is a full row rank generator, trivial hull makes $GG^t$ invertible. The matrix
\[
                G^t(GG^t)^{-1}G
\]
has image the code in column convention and conjugates under coordinate permutations. This explains the relevance of weighted edges. At nonzero hull this formula is unavailable. Sendrier's support splitting algorithm \cite{Sendrier} approaches reconstruction by invariants of coordinates.

The closest direct precedent for our query encoding is \cite{BMPW}. We give the multiplicity argument in full, including the case of several pins in the same class of columns. We consider the permutation action throughout. Independent changes of scale on individual coordinates lead to a separate equivalence relation. Levet \cite{Levet} uses code equivalence in parallel algorithms for group isomorphism. Parallelism of the entire algorithm and nonadaptivity relative to a decision language are different requirements.

\subsection{Linear actions and tensors}

The algorithmic background includes the permutation group methods of Furst, Hopcroft and Luks \cite{FHL}, the stabilizer-chain treatment in Seress \cite{Seress}, the use of restricted composition factors in graph comparison \cite{Luks82}, and Luks's work on solvable matrix groups \cite{Luks92}. In particular both splitting over a permuted direct sum and the affine correction in subspace transport occur in the last reference. We make no priority claim for solvable subspace transport. The direct proof later in this paper uses a permutation representation throughout and gives details of the field degrees in the recursive splits.

The reduction of simultaneous tensor constraints to an ordinary three-way array has a substantial history. We use the linked-partition theorem of Futorny, Grochow and Sergeichuk \cite{FGS} in the formulation of Grochow and Qiao \cite[Thm.~5.3]{GQ4}. The broader equivalence of isomorphism problems for tensors, groups and forms is studied in \cite{GQ1}. In particular a decision reduction can encode a collection of constraints without furnishing the stabilizer order of the original object from the order of the enlarged one. We use such encodings only to obtain decision bits. We count in the original spaces.

The special-linear comparison question of Chen, Grochow, Qiao, Tang and Zhang \cite[Question~1.9]{CGQTZ} motivates keeping track of the determinant of each lift. Even knowledge of the full induced permutation group can leave a large kernel on the slots. For example, after matching two spanning sets, a third-slot radical supplies a full general linear group and a space of shears. Our results do not give an unrestricted reduction for this question.

\section{From decision bits to cosets}\label{sec:batch}

Our convention for composition is $uv(x)=u(v(x))$. For an object $X$ attach a finite set $\Omega_X$. Suppose that $X$ and $Y$ have a set of comparisons, with identities, inverses and composition, each comparison inducing a bijection of attached sets compatibly with these operations. We call a bijection realized if at least one comparison induces it. Write $G_X$ for the group of realized self-bijections and $I(X,Y)$ for the set of realized bijections. For $a\in I(X,Y)$,
\[
           I(X,Y)=aG_X=G_Ya,\qquad aG_Xa^{-1}=G_Y.
\]
For example, two lifts of $a$ can differ nontrivially in their action on the original spaces. The equalities follow by composing comparisons and taking inverses before passing to the attached sets.

\subsection{The external proposition}

The orbit of an ordered tuple under a permutation group is taken under the diagonal action. Tuple entries may repeat. For two explicit permutation groups $G,G'$ on $m$ points and a bijection $a$ conjugating them, the orbit correspondence through length $b$ sends each orbit of $G$ on $j$-tuples to the orbit of its image under $a$, for $1\le j\le b$. A table saying which tuple pairs occur under some member of $aG$ is equivalent. In one direction test membership of the target tuple in the indicated orbit. In the other direction search this polynomial length table for any image of one representative. The exponent here depends on $b$.

\begin{quote}
\textbf{Orbit correspondence hypothesis} \cite[Prop.~2]{Kaled}.
For $b=40\cdot38$, given generators of $G,G'$ and the above correspondence for some unknown $a$, a deterministic polynomial-time algorithm produces a coset $cH$ of bijections with $H$ solvable, containing at least one element of $aG$.
\end{quote}

We use the proposition only on realizable data between already known groups. It need not detect an inconsistent table. It also need not tell us the intersection of its answer with $aG$.
Even when the table is known, verification solely by testing agreement with the table would need justification. For instance, if $m\ge b+2$, the alternating and symmetric groups in their natural actions have the same orbits on tuples through length $b$. One can correct the sign of any proposed permutation on a tuple using two unused letters. A table together with a requirement to realize the underlying structure contains strictly more usable information than the table alone in such an example.

\subsection{Two requirements on a class of objects}

A pin is a prescribed pair of a source and target point. We require the following procedures.
\begin{enumerate}
\item One can decide existence of a comparison with a given partial bijection of points by a polynomial-time transformation to a query, or answer locally. Self-queries use this same procedure.
\item Given a coset $cH$ with $H$ solvable, one can find a realized bijection in it or report that none exists, without further queries. The result need only be one point bijection.
\end{enumerate}
We refer to the second procedure as filtering the coset. Pins can first be imposed on the coset itself. In applications a color partition is part of the objects. It can be required during filtering by a list of indicator vectors. In a field of characteristic two the two entries zero and one are still distinct.

\begin{prop}[Kaled's descent with a filter]\label{prop:desc}
With the orbit correspondence hypothesis and the two procedures, one batch computes $G_X,G_Y$ by generators, together with $I(X,Y)$ as a coset or the empty set. The batch bound is as in Theorem~\ref{thm:code} for attached sets of size $m$.
\end{prop}
\begin{proof}
Order the points $1,\ldots,m$ on each side. For every $i=1,\ldots,m$ ask the self-queries fixing all points before $i$ and specifying up to $b+2$ additional images, on each side. Ask all cross-queries with at most $b$ prescribed pairs, including the empty prescription. Inconsistent pins are false locally. There are at most $m^{2j}$ ways to give $j$ additional pairs, even allowing repetitions. This gives the asserted count after summing over prefixes.

On $X$ let $G_i$ fix the prefix before $i$ in $G_X$. We have $G_{m+1}=1$. Suppose $H=G_{i+1}$ is known. For every possible image $y\ne i$ of $i$ under $G_i$, the answers allow us to choose $z$ with
\[
                   i\longmapsto y,\qquad z\longmapsto i
\]
simultaneously realizable. Indeed the preimage of $i$ in any such bijection works. This includes the possibility $z=y$.

Fix both pins as well as the prefix. The source group fixing the pinned domain is $H_z$, while the target group fixing the image is $H_y$. They are computable from $H$ by stabilizer chains. The set of realized bijections obeying the pins is a coset of the former group and a translate of the latter on the left. Further prescriptions on up to $b$ points therefore supply exactly the promised orbit correspondence between these two known groups. Apply the hypothesis. Impose the original pins again inside the returned solvable coset and filter by the actual object. At least one member survives. The procedure finds a representative taking $i$ to $y$ in $G_i$.

Together with the identity these representatives cover the cosets of $H$ in $G_i$. Indeed any two permutations in $G_i$ agreeing at $i$ differ on the right by an element fixing $i$ as well. This determines generators for $G_i$. Repeat down to $i=1$, and independently on $Y$.

If the empty cross-query succeeds, both groups are now available and the cross-table gives their promised orbit correspondence. Apply the same proposition and filter once more. Multiply the resulting point bijection by the whole source group. This last multiplication, rather than taking the filtered subset as final output, recovers the full answer. When sizes differ skip the cross-step. For an empty set use the empty comparison query and the trivial point group.
\end{proof}

\subsection{Operations on explicit answers}

We give the data conventions because the lifting of matrices from subgroups will be needed repeatedly. Basic permutation algorithms \cite{FHL,Seress} supply a stabilizer chain, orbits with transporters, order, generator reduction and constructive membership, in time polynomial in the degree and input length. We retain straight-line expressions in the generators. A straight-line expression records successive products and inverses with reuse of previous values. Expanding these expressions into strings of generator names could change the time bound.

Given a coset $cH$ and a requirement $u\mapsto v$, test whether $c^{-1}v$ lies in the orbit of $u$ under $H$. In the positive case take a corresponding $h\in H$ and replace $cH$ by $ch H_u$. This proves the assertion about subsequent pins by induction. The number of elements is the order of the remaining group. For the lexicographically least member, impose the least image still available at each point in order. If a smaller member existed it would have a smaller available image at the first discrepancy.

When $H$ acts on a second polynomial size point set, use its joint permutation representation on the disjoint union. The pointwise stabilizer of that second set gives the kernel of the auxiliary action, with full lifts. On linear spaces the matrix of any generator expression is obtained by executing its operations on the corresponding input matrices. If the kernel of a representation is nontrivial, reducing generators by the auxiliary action alone could lose movements needed later. We always reduce them in the original faithful permutation group.

These conventions also deal with nonlinear descriptions of objects. If a procedure constructs generators for a subgroup on one layer and passes to another layer, the two representations must agree on the same abstract subgroup. All changes of basis in intermediate spaces are fixed before invoking a new transporter test. We will use the entire stabilizer returned by a test, even when a single representative would suffice to verify the current constraint.

\section{Solvable linear transport}\label{sec:luks}

\begin{lem}[Linear constraints]\label{lem:sol}
Let $H$ be solvable, given by faithful permutations of degree $m$. Suppose additional actions are given by compatible matrices on the generators over explicit finite fields. In polynomial time one can impose subspace transport for linear actions and vector transport for affine actions, including a list of these conditions in a coset. This gives all solutions by a representative and generators or detects emptiness. The time is polynomial in the total bit length.
\end{lem}

\begin{proof}
First pull back the target along the coset representative. A change of ambient space is allowed, provided that a change on the representative is given and the source group acts on the source space. Treat a single linear action $A$ on $V$ over $k$. We need $A(h)U=U'$ for subspaces of $V$. Form the group on $k^m\oplus V$ with generators
\[
                    P(h)\oplus A(h),
\]
where $P$ is the permutation matrix representation. Denote it by $J$. It is isomorphic to $H$ since the permutation block is faithful, and all prime divisors of its order are at most $m$. Replace $U,U'$ by their copies in $0\oplus V$.

Let two independent copies of $J$ act on two copies of the space. Adjoin the involution exchanging the copies. The resulting group $W$ is solvable and has order $2|J|^2$, for nonzero ambient space. Apply Luks \cite[Thm.~3.2(7)]{Luks92} to find generators of the stabilizer of the subspace
\[
                           U\oplus U'
\]
in $W$. The theorem charges the largest prime divisor of the order other than the characteristic by value. Here that parameter is bounded by $\max(2,m)$, including in arbitrarily large characteristic. No order factorization of a general linear group is involved.

A stabilizer element interchanging the two copies restricts on the first to a desired movement from $U$ to $U'$. Conversely a movement and its inverse give such a stabilizer element. The homomorphism to the permutation group of the two copies has image of size at most two. A nontrivial image is detected on the generators. Compute its kernel using Schreier generators. The kernel is
\[
                            J_U\times J_{U'},
\]
so the first projection gives the full source stabilizer. Read all recovered permutations from the faithful matrix blocks. Trivial ambient cases may simply be handled directly.

For an affine action $v\mapsto A(h)v+d(h)$ replace the action by
\[
        \begin{pmatrix}A(h)&d(h)\\0&1\end{pmatrix}
\]
and impose the transport of the line through $(v,1)$ to that through $(v',1)$. The last coordinate fixes the coefficient of proportionality. For a list of conditions, after each success update the representative and the generators and then impose the next condition. The data conventions of the preceding section ensure polynomial size and preserve all solutions.
\end{proof}

A distinct proof with time polynomial in the characteristic is given in the final sections. It supplies an alternative when the characteristic is fixed and shows how the recursion can be realized directly in permutation data. The next result, used to impose determinants after the solvable filtering is finished, has no solvability assumption.

\begin{lem}[Several characters at once]\label{lem:scalar}
Let $H$ be any permutation group of degree $m$. Let
$\lambda_i:H\to k_i^\times$ be characters specified on generators, with each $k_i$ an explicit finite field. One can find the simultaneous inverse image of specified values as a coset in deterministic polynomial time.
\end{lem}

\begin{proof}
Take $M=\operatorname{lcm}(1,\ldots,m)$, with the empty least common multiple set to one. Its bit length is polynomial, and all maximal prime powers dividing it are obtained by sieving up to $m$. Since permutation cycles have lengths at most $m$, every image element has order dividing $M$. A proposed value $v_i$ must satisfy $v_i^M=1$.

For every coordinate $i$ and each maximal prime power $a$ dividing $M$ use a \emph{separate} action of $H$ by multiplication by $\lambda_i(h)^{M/a}$ on the orbit of $1$ in $k_i$. The orbit has size at most $a\le m$ by the root bound for $X^a-1$. Enumerate it by traversing generator edges. On this set require $1$ to go to $v_i^{M/a}$, failing if that point is absent. Impose the point constraints simultaneously in the disjoint union with the original permutation action.

For every survivor the quotient of its $i$th value by the proposed value has order dividing $M$ and every $M/a$. Their greatest common divisor is one. This argument includes $M=1$. The computed coset is therefore exact.
\end{proof}

The product of the several separate orbit sizes need not be polynomial. The disjoint union avoids that cost. A coset $cH$ with an induced linear map on $c$ is treated by dividing the required determinant by its value on $c$. A list of monomial equations in forced determinants is also covered by this lemma. Form the indicated products and powers on each generator, using binary powering and inversion on nonzero values.

\section{Code queries}\label{sec:codes}

A row operation on a generator matrix is a simultaneous change of all its columns. It preserves equality of columns, including the zero class. This simple fact makes it possible to encode a long prefix and a bounded number of additional pins in a single uncolored comparison.

\begin{lem}[Marking repeated columns]\label{lem:pin}
Over any field, equivalence of two length $m$ linear codes respecting a partial bijection of coordinates can be tested by one ordinary permutation equivalence question of the same dimension and length at most $2m^2$ for $m\ge1$, or decided immediately.
\end{lem}
\begin{proof}
Take full row rank generators $B,B'$ of equal row dimension $r$, after rejecting unequal dimensions. A coordinate permutation $\pi$ is an equivalence precisely when a single $R\in\GL_r(k)$ sends each column $b_i$ to $b'_{\pi(i)}$. In fact the two permuted full row rank matrices span the same row space exactly when their rows are related by an invertible matrix. The assertion also holds with $r=0$ under the empty matrix convention.

First check consistency as a partial bijection. On the pinned indices require equality of columns on one side exactly when the corresponding columns are equal on the other. For each pinned class compare its total multiplicities in the two original matrices, counting unpinned copies also. Test agreement of zero status. Any mismatch gives a negative answer by the invertibility of $R$.

Order the distinct pinned classes in corresponding order $1,\ldots,s$. Replace \emph{all} copies in each such class $j$ by exactly $m+j$ copies on both sides. The two new lengths agree. The original supports of the column multisets are unchanged, so the row ranks stay equal to $r$. Each resulting class has multiplicity at most $2m$ and there are at most $m$ classes. This proves the length bound.

A pinned equivalence gives an equivalence of the enlarged multisets by the same $R$. Conversely an equivalence of the new codes induces a row transformation matching classes of the same multiplicity. The large multiplicities are unique and disjoint from all unchanged counts. This forces the designated pairs of column values. Restore the original multiplicities. Within a matched pair of classes, the prescribed partial bijection extends to a bijection because the two totals agree. Combining them yields a coordinate permutation realizing all the original pins.
\end{proof}

\begin{ex}
Take the columns $(u,u,0,v,u,v)$, with $u,v$ independent, and pin two occurrences of $u$ and the zero position. A consistent target has three copies of the value paired with $u$, regardless of how many of them occur in the pins. Mark the class of $u$ by seven copies and the zero class by eight. The total length is then seventeen. Marking each pinned occurrence by a separate new multiplicity would not yield separate classes, since the two columns themselves are equal. It is the extension of the prescribed bijection \emph{within} the recovered class that handles the two pins.
\end{ex}

\begin{proof}[Proof of Theorem~\ref{thm:code}]
Use the coordinate set as the attached point set. Pinned queries are available by Lemma~\ref{lem:pin}. In a given solvable coset $cH$ transport $C$ onto $c^{-1}C'$ in the permutation representation, using Lemma~\ref{lem:sol}. This is exactly the desired filter. Apply Proposition~\ref{prop:desc}. The coset size is the order of the source group when nonempty. The point constraints and greedy minimum procedure after that proposition give the rest. Length zero requires the unique empty permutation.
\end{proof}

\subsection{Indexing the answer}

\begin{cor}\label{cor:rank}
The same batch allows ranking and unranking coordinate equivalences in lexicographic order, with the index given in binary, also subject to later pins.
\end{cor}

\begin{proof}
First impose any additional pins, and suppose the coset is now $cH$. The possible images of the first undecided position $i$ form $c(H i)$. For each image the corresponding subcoset has cardinality $|H_i|$. These subcosets occur as consecutive intervals in increasing image order, since all earlier coordinates are fixed. Given an index starting at zero, divide it by $|H_i|$ and select the image at the quotient index. Continue with the remainder inside its subcoset. Reject an index outside $[0,|H|-1]$ before this procedure. The inverse procedure adds the sizes of skipped intervals. At most $m$ refinements are required and all numbers have at most $1+\log_2(m!)$ bits up to rounding.
\end{proof}

This also permits exact uniform sampling in expected polynomial time using independent bits after the answers arrive. Sample an index by rejection in the smallest binary interval containing the indices. The probability of acceptance is more than one half, unless the count is one, in which case the index is fixed.

\subsection{Several spaces on the same coordinates}

\begin{cor}\label{cor:list}
For ordered systems $(C_1,\ldots,C_r)$ of linear codes on a common set of $m$ coordinates, even over different finite fields, the same one-batch conclusions hold relative to simultaneous decision for such systems. The number of spaces is part of the input. One may also prescribe signs of the resulting permutations during postprocessing.
\end{cor}

\begin{proof}
The attached points are still single coordinates. In a solvable coset impose the subspace conditions successively by Lemma~\ref{lem:sol}, always using the full remaining group on the same coordinates. For queries put two coordinates in one class when their columns agree in \emph{every} matrix. Each row transformation in the tuple preserves the corresponding equality relation. Simultaneous equivalence therefore preserves the joint classes.

Use Lemma~\ref{lem:pin} on the tuples of column values, repeating a position in all matrices at once. If the enlarged lists are equivalent, the separate row transformations match the tuples, so the same restoration inside each class gives one coordinate permutation satisfying all the pins and all the original code tests. This proves both procedures required for the descent. To prescribe sign use the ordinary sign homomorphism into $\F_3^\times$ on the result, independent of every input characteristic, and apply Lemma~\ref{lem:scalar}.
\end{proof}

The joint decision oracle in this corollary is essential to the argument. Separate answers for the constituent codes may use different coordinate bijections.

\section{A checker with a single round}

We record a consequence for permutation equivalence in the program-checking model of \cite{BK}. Consider a fixed total deterministic Boolean program $P$ for the decision problem, with no promise on its correctness. A checker accepts a correct program on every input. Whenever $P$ gives the wrong answer on the given input the checker must reject with high probability. There is no requirement to accept a program that happens to be correct just on that instance. We follow the two-sided use of a search reduction in \cite{Kaled}.

\begin{prop}
Under the orbit correspondence hypothesis, for any integer $t\ge1$ one batch of calls to $P$ suffices for a checker with perfect completeness and probability at most $2^{-t}$ of accepting a wrong answer. Its time is polynomial in input size and $t$, apart from the cost of the calls.
\end{prop}

\begin{proof}
In the batch include the input itself and the deterministic search queries of Theorem~\ref{thm:code}. If $P$ says yes on the input, accept only if the decoder produces a permutation that passes direct verification. Decode with a fixed polynomial time bound for honest answers, rejecting a timeout or malformed output. This convention prevents any unpromised use of the orbit correspondence algorithm from affecting soundness or running time. A false affirmative answer can never pass.

For a negative answer use independent challenges in the same batch. Put $C_0=C$ and $C_1=C'$. Take a fair bit $i$ and choose a nearly uniform permutation $\pi$ of the coordinates. Query
\[
                (C_0,\pi C_i)
\]
with both spaces encoded by canonical reduced row bases. Demand answer yes exactly for $i=0$. When the two spaces are inequivalent a correct program passes for every permutation. When they are equivalent and $\pi$ is uniform, the distribution of the question is independent of $i$, because the orbit is the same and the fibers have the same cardinality. The success probability of any fixed Boolean rule is then one half.

For a worst-case polynomial time bound, choose a uniformly random integer with $\lceil\log_2(m!)\rceil+3$ bits and reduce it modulo $m!$. Unrank the resulting permutation. Each residue has either of two consecutive multiplicities, so the total variation distance to uniform is at most $1/8$. This changes the one-trial bound to at most $5/8$. Use $2t$ independent trials. Since $(5/8)^2<1/2$, a wrong negative answer passes with probability at most $2^{-t}$. All questions in both branches were determined before looking at the answer on the input.
\end{proof}

One can decide format mismatches locally and check the program's answer directly. Using row reduction in the challenge is important. Two encodings of the same code need not have the same distribution under permutation of columns alone.

\section{Linear algebra over an unsplit center}\label{sec:alg}

The distinction between finding the center of an algebra and finding every primitive idempotent in that center matters for the uniform bound. The latter can require polynomial factorization over a large finite field. We describe all operations needed here without factoring a polynomial over such a field. For general background on finite-dimensional algebras see \cite{Pierce,Lam}. Algorithmic treatments include \cite{Ronyai,CIK,IQ}. We use the structure theorem for semisimple Artinian rings, Wedderburn's finite division ring theorem and separability of finite fields.

\subsection{Radical from characteristic coefficients}

Let $A\subseteq\End_k(V)$ be a unital matrix algebra on an $n$-space with a basis supplied. Use the regular representation if only a multiplication table is given.

\begin{lem}\label{lem:rad}
One can compute $J=\rad A$ by deterministic linear algebra and characteristic polynomials in time polynomial in the input length.
\end{lem}

\begin{proof}
We give the coefficient argument because ordinary trace on a faithful module can vanish on a whole simple block. Over an algebraic closure $\bar k$ the radical becomes $\bar k\otimes_k J$. Indeed the extended ideal is nilpotent and its quotient is semisimple by separability. Write the quotient there as
\[
          \prod_{\nu=1}^s M_{d_\nu}(\bar k)
\]
and denote the projection of $x$ by $x_\nu$. For any composition series of $\bar V$, let $m_\nu$ be the multiplicity of the simple module at $\nu$. Each $m_\nu$ is positive. The ideal annihilating every factor of this series lowers the filtration strictly and is therefore nilpotent by faithfulness. The absence of a component would put its full preimage with all other coordinates zero inside this nilpotent ideal, which is impossible. In a basis adapted to the series,
\[
          \det(1+tx\mid V)=
                 \prod_{\nu=1}^s\det(1+t x_\nu)^{m_\nu}.
\]
This equality is used in the proof only. We never form the series.

Start with a two-sided ideal $L=A$ containing $J$. At every step $\bar L/\bar J$ is a product of a subset of the simple blocks. Call the remaining indices active. If none are active, every displayed polynomial on $L$ is constant. Otherwise put
\[
              e=\min_{\nu\ \mathrm{active}} p^{v_p(m_\nu)} .
\]
All positive coefficients of degrees below $e$ vanish on $L$. In degree $e$ the coefficient $c(x)$ is the $e$th power of the linear form
\[
      \ell(x)=\sum_{\nu:\ \mathrm{active},\ p^{v_p(m_\nu)}=e}
                        (m_\nu/e)\operatorname{tr}(x_\nu).
\]
The integer coefficient is taken in the prime field, which is fixed by this power. This follows by raising the corresponding determinant to its prime-power part first. There are no cross terms in degree $e$.

This linear form is nonzero over the closure by testing a single matrix unit in one active block of minimum valuation. Therefore $e$ is exactly the first positive degree with a nonzero coefficient on at least one member of a $k$-basis of $L$. If no such degree occurs, stop. Otherwise the inverse $e$th power on $k$ is an inverse Frobenius iterate. Applied to the measured coefficients it gives the restriction of $\ell$ to $L$, in the ground field. Compute
\[
          L'=\{x\in L:\ell(yx)=0\text{ for all }y\in A\}
\]
by testing a basis of $A$. Over the closure the trace pairing on a full matrix algebra is nondegenerate in every characteristic, as witnessed by matrix units. Since $y$ can be independently specified in the simple blocks, this step removes exactly the active components of minimum valuation. It retains the radical and gives a strictly smaller two-sided ideal. Descending back to $k$ follows from the linear equations defining $L'$.

The iteration ends at $J$ in at most $\dim A$ strict steps. Computing characteristic coefficients uses polynomially many field operations, for example by division-free determinant computation \cite{Berkowitz}. The exponent $e$ used at a step is at most $n$. All Frobenius operations use polynomially many bits and field operations.
\end{proof}

\begin{ex}
In the representation of $M_a(k)$ by $p$ equal diagonal copies, the trace on the entire representation is zero. The coefficient in degree $p$ is $\operatorname{tr}(x)^p$. Its pairing with left multiples recovers the zero radical. If a second simple component occurs $p^2$ times, the same test leaves that component in the ideal, and the next step reads degree $p^2$. Thus a single replacement for the trace with a fixed degree need not suffice.
\end{ex}

\subsection{Ranks on central factors}

Write $B=A/J$, and let $E$ be its center, obtained by commutator equations. It is a product of finite fields, abstractly
\[
          E=\prod_\nu E_\nu,\qquad
          B=\prod_\nu M_{a_\nu}(E_\nu).
\]
Here the indices run over the ground-field components, unlike those in the preceding proof. Denote the abstract central identity of a factor by $e_\nu$. For any finite $E$-module $M$, the \emph{rank at a factor} is $\dim_{E_\nu} e_\nu M$. This may vary with $\nu$.

\begin{lem}\label{lem:ranks}
For an $E$-module $M$ given by the action of a basis of $E$, one can compute every sum
\[
            u_r(M)=\sum_{\dim_{E_\nu} e_\nu M=r} e_\nu
\]
in time polynomial in the bit length, including $u_0(M)$. Explicit identification of the separate fields is unnecessary.
\end{lem}

\begin{proof}
For $z\in E$, kernel and image of multiplication by $z$ are complementary ideals, because on each field that multiplication is zero or invertible. Project the unit onto the two summands by linear equations. This gives the idempotents needed to split any calculation into the parts where a proposed pivot is zero and where it is a unit. On the latter part compute its inverse by linear equations.

Take a list $v_1,\ldots,v_l$ spanning $M$ over $k$. Use the presentation
\[
                  E^l\longrightarrow M,\qquad
                  (z_i)\longmapsto\sum_i z_i v_i.
\]
Compute a $k$-basis of its kernel. This list generates the kernel over $E$ as well, since the kernel is an $E$-submodule. Regard the list as a matrix of columns over $E$. Compute the ranks of this matrix on factors by Gaussian elimination with the pivot rule above. After a split continue on the two parts with their own valid pivot histories. There are at most $\dim_k E$ nonzero final parts, since their identities are independent over $k$. On each branch there are polynomially many pivot tests, all over vector spaces of dimension at most that of the input algebra and presentation. A rank $d$ part has module rank $l-d$. Summing the computed idempotents for each rank gives the result. The case of zero generators gives rank zero everywhere.
\end{proof}

The sums in this lemma are intrinsic. The intermediate elimination choices need not be respected by any comparison. This difference is useful when a permutation of components is itself unknown.

\subsection{Projective modules and their comparisons}

Let $M,M'$ be left modules over $A,A'$ respectively. The top of $M$ is $M/JM$. An algebra isomorphism $\varphi:A\to A'$ gives a center isomorphism $\bar\varphi:E\to E'$ on the semisimple quotients. An intertwiner relative to $\varphi$ is a linear map $g$ satisfying $g(am)=\varphi(a)g(m)$.

\begin{prop}\label{prop:top}
For projective $M,M'$ of equal dimension there is an invertible intertwiner relative to $\varphi$ if and only if
\[
     \bar\varphi\big(u_r(M/JM)\big)=u_r(M'/J'M')
                       \qquad\text{for all }r.
\]
For an explicit $\varphi$ one can construct an intertwiner when it exists in deterministic polynomial time. For a coset of algebra maps with solvable permutation parameter group, one can impose the entire test by linear transport in that group.
\end{prop}
\begin{proof}
An isomorphism induces the corresponding isomorphism on tops, giving the necessity. Conversely regard $M'$ as an $A$-module via $\varphi$. Under the matched factors of the quotient, the matrix sizes and center extensions agree. Over $M_a(F)$ there is one simple module, of dimension $a$ over $F$. Equality of the ranks in the proposition gives equality of all its multiplicities on the two tops. Hence the tops are isomorphic as modules.

Compose the projection to the source top with such an isomorphism. Projectivity of $M$ lifts the result along $M'\to M'/J M'$ to a homomorphism $g:M\to M'$. Its image $U$ satisfies $U+JM'=M'$. Then $M'/U=J(M'/U)$, and iteration up to a nilpotence exponent of $J$ shows $M'=U$. Equal dimensions prove invertibility.

For construction at a fixed $\varphi$ one can use deterministic module isomorphism \cite[Cor.~3]{CIK}, directly or on tops followed by linear lifting equations. In the coset case each map induces a linear map on the centers, since radicals and centers are intrinsic. The conditions are a polynomial size list of vector transports, handled by Lemma~\ref{lem:sol}. No search for an intertwiner is made until a member of the filtered coset has been found.
\end{proof}

Projectivity is testable as part of the hypotheses. Take the free left module on a vector space basis of $M$ and its evident module surjection onto $M$. A module section is determined by linear equations. Existence of such a section is equivalent to being a direct summand of a free module, and projectivity gives precisely the required lift of the identity. This argument also explains why checking the top of an arbitrary module is insufficient. The regular module of $k[x]/(x^2)$ and its simple quotient have the same top. Equal total dimensions can be enforced in counterexamples by taking two factors of this algebra and interchanging which factor acts on a regular module and which acts on a simple module, with the algebra map fixed to be the identity.

\subsection{Counting units}

\begin{lem}\label{lem:units}
Given a unital finite-dimensional algebra $A$ over $k$, its number of units is deterministically computable in time polynomial in the bit length.
\end{lem}
\begin{proof}
Use Lemmas~\ref{lem:rad} and~\ref{lem:ranks} with $M=B$, considered as an $E$-module. Rank $a^2$ groups together precisely the factors of matrix size $a$. On the corresponding summand $E_a$ of the center, take the linear transformation $F:z\mapsto z^q$. For each $1\le d\le\dim_k E_a$ compute
\[
 t_d=\dim_k\ker(F^d-1)=\sum_e n_e\gcd(d,e),
\]
where $n_e$ counts field factors of degree $e$ in $E_a$. Indeed the fixed elements in a field factor form its subfield of size $q^{\gcd(d,e)}$ \cite{LN}.

To invert this system use $\gcd(d,e)=\sum_{r\mid d,\ r\mid e}\phi(r)$, with $\phi$ Euler's function. First determine $\sum_{r\mid e}n_e$ for each $r$, where the summation is over multiples $e$ of $r$, by processing the equations for $d$ in increasing order and dividing the remaining term by $\phi(d)$. Then recover $n_e$ in decreasing order by subtracting proper multiples. All indices are bounded by the dimension of the algebra.

A lift of a unit modulo a nilpotent ideal is invertible, by the finite geometric series for the correction of a product congruent to one. Every such unit has exactly $q^{\dim_k J}$ lifts. Writing $n_{a,e}$ for the recovered counts, the answer is
\[
       q^{\dim_k J}
       \prod_{a,e}
       \left(\prod_{i=0}^{a-1}(q^{ea}-q^{ei})\right)^{n_{a,e}}.
\]
The inner product counts successive independent columns. The answer is bounded by $q^{\dim_k A}$ and the displayed arithmetic takes polynomial bit time.
\end{proof}

\section{From marked systems to ordinary tensors}\label{sec:packing}

Our queries use auxiliary vector spaces, linear maps, bilinear maps, vectors, subspaces and one trilinear form. For clarity we give a polynomial-size encoding and keep track of which equivalences are being used. All auxiliary names are ordered, so comparisons do not permute spaces with different names.

\begin{lem}\label{lem:encode}
Existence of a simultaneous comparison of a polynomial size list of the above data reduces deterministically to one ordinary $\TI$ decision over the same field.
\end{lem}

\begin{proof}
A specified subspace is encoded by a new space with its inclusion, so its map is forced by the ambient one. Tensor products can be specified by the bilinear map on pure tensors, since these span. Dual coordinates transform by the inverse transpose. If needed, a map on a dual can be imposed by evaluation into a fixed unit line. To fix the unit line one uses its field multiplication, since its nonzero multiplier must equal its own square.

A bilinear map has a three-index array with the output variance opposite to the inputs. Linear maps and distinguished vectors use this same convention with missing factors supplied by the fixed unit line. Equivalently take the direct sum of all tensor occurrences in each of three directions, allocating a fresh block for every occurrence. Each constraint occupies a separate block triple and all other entries are zero. Link copies of each named space by equality of coordinate changes, or inverse transpose when the variances differ. To pin the unit line in this description one may use the same multiplication tensor with its three copies linked. A linked block comparison of the resulting pair is exactly a simultaneous comparison of the initial data.

Use the linked-partition reduction \cite[Thm.~4.1]{FGS}, in the polynomial size formulation \cite[Thm.~5.3]{GQ4}. Its inputs are partitions in the three directions together with equality and contragredient links on equal dimensional blocks. These are precisely the links above. It produces ordinary partitioned tensors, retaining just the requirement of block diagonal changes on each direction. The new lengths are polynomial in the original lengths and the numbers of parts. This distinction matters for a growing list of marks.

Here is one way to remove the remaining partitions. We include details so that there is no iteration with a separate size increase per point. Use covariant trilinear notation. Suppose we are removing the partition on $X=\bigoplus_{i=1}^a X_i$ in a form on $X,Y,Z$. Write $D=1+\dim Y+\dim Z$. For each $i$ let
\[
                  h_i=(a+i)D,\qquad U_i=k^{h_i}.
\]
Enlarge $Y$ by the $U_i$ and $Z$ by the spaces $(X_i\otimes U_i)^*$. Add the trilinear terms
\[
        (x,u,\lambda)\longmapsto\sum_i\lambda_i(x_i\otimes u_i)
\]
on these summands, with no mixed entries. The untouched partitions in $Y,Z$, if present, retain their original parts with separate new parts appended. On a direction already freed, the whole enlarged space stays unpartitioned.

At a vector $x$ the rank of the slice on the two enlarged slots is the original rank plus
\[
                        \sum_{i:x_i\ne0}h_i .
\]
Indeed the new matrix blocks are disjoint and $u_i\mapsto x_i\otimes u_i$ is injective for nonzero $x_i$. Original ranks are less than $D$. The intervals $[h_i,h_i+D-1]$ are disjoint and lie strictly below $2h_1$. Therefore the vectors with ranks in the $i$th interval are exactly $X_i\setminus\{0\}$. Any new comparison preserves all the old parts in the direction just freed.

For the converse implication from an enlarged comparison, fix its map on $X$ and pull the target back in this direction. The remaining problem is equivalence of an ordered list of matrices from $Y$ to $Z^*$, one per chosen basis vector of $X$. With partitions it is a representation of a quiver with a vertex for each part of $Y$ and $Z^*$, taking a single vertex for an unpartitioned direction. For each basis vector use one arrow for each ordered pair of parts in the two directions, carrying the corresponding matrix block. An isomorphism of this representation is exactly simultaneous row and column equivalence with the remaining partitions.

The enlarged representations are direct sums of the original data and the added representations, allowing zero spaces at the unused vertices. The two added representations are isomorphic. Indeed the map already fixed on $X$ is block diagonal, and each of its blocks can be compensated on the new dual tensor factor, with the $U_i$ fixed. By Krull--Schmidt cancellation for finite-dimensional representations \cite{ARS}, the original data are isomorphic. For this use of cancellation the quiver is finite and has no paths of length two, so its path algebra is finite dimensional. In the forward direction extend a given old comparison by these same compensating maps. This proves equivalence in both directions.

Perform the construction once on each of the three directions. The number of steps is three, independently of the number of parts. Each step adds polynomial dimension and polynomially many blocks, copies entries and inserts only field constants. The case of zero-dimensional named spaces can be simplified first by removing vanishing maps. This proves the lemma.
\end{proof}

\subsection{Finite sets and lines}

A set of $m$ points is represented by the coordinate algebra $k^m$ with its multiplication. An invertible multiplicative map fixes its identity since it is surjective. The primitive idempotents are precisely the standard basis, as follows by solving each coordinate equation $x_i^2=x_i$. Thus the comparators on this space are exactly permutation matrices. A color class can be specified by the sum of its primitive idempotents. This works even when its size is zero in $k$ because no nonzero summands share a coordinate.

For a set of vectors, the linear map from the coordinate algebra taking each primitive idempotent to the specified vector expresses compatibility with the slot map. For operators use a bilinear action on the slot in place of the linear map. For a set of lines $(L_i)$ on $X$, specify
\[
              \bigoplus_i e_i\otimes L_i\subseteq k^m\otimes X.
\]
The ambient tensor product map is forced as in the proof. This implements exactly the transport of lines independent of the chosen basis vectors of those lines. Distinguished points are marked by their idempotents. For a list of pins, mark the idempotents in corresponding order on the two sides. Even a prefix of length $m$ adds polynomially many data.

All these constructions concern existence. Additional stabilizers in a query instance resulting from erasure of partitions have no bearing on the number of comparisons we compute.

\subsection{Unmarked inputs and the attached set}

We say a rule for data is intrinsic if it runs in polynomial time and for every comparison the actual slot maps take the recovered data to the data on the target. An arbitrary output order of a recovered set is allowed. A spanning list obtained by an arbitrary coordinate basis choice need not have this property. An intrinsic set of vectors on a slot containing a nonzero vector must include every nonzero multiple of that vector. Indeed slot scaling is compensated by the inverse scaling on another slot. This explains the cost of using vector sets over large fields and why we shall also work with operator sets on which compensating scalars have no effect.

For an example of an intrinsic construction, if a given set of lines is computable and preserved by comparison and the field has polynomial cardinality, one may take the union of all nonzero vectors on the lines. The union spans precisely when the lines span, and has polynomial length. A subsequent choice of one distinguished vector in the algorithm will require explicit handling of its possible images.

\section{Two spanning sets}\label{sec:two}

Let $T:X\times Y\times Z\to k$ have sets $S\subseteq X$ and $U\subseteq Y$ as in the theorem. Use the disjoint typed union as permutation set. Pins for the queries are available by marking vectors. The sets themselves, if required as additional data, can be marked by the coordinate algebras $k^S,k^U$ with their multiplication maps and linear evaluation maps sending the primitive coordinate idempotents to the corresponding vectors. Mark the sums for colors. An algebra isomorphism permutes these idempotents, and every permutation gives such an isomorphism. Use Lemma~\ref{lem:encode} for one ordinary tensor decision per query.

The complete filter consists of three subspaces in permutation modules. Match the two kernels
\[
 \ker(k^S\to X),\qquad\ker(k^U\to Y)
\]
of the displayed evaluations. Then match the image of
\[
 L:Z\longrightarrow k^{S\times U},\qquad
 z\longmapsto (T(s,u,z))_{s,u}.
\]
Require matching ambient dimensions throughout. These tests are necessary. The first two give unique invertible slot maps by passage to quotients. The last gives the third map modulo the radical $\ker L$, and any invertible lift works by multilinearity and spanning. Thus they suffice and Proposition~\ref{prop:desc} applies.

For counting, let $a=\dim\ker L$ and $r=\operatorname{rank}L$. Every realized permutation has exactly
\[
 |\GL_a(k)|\, |k|^{ar}
\]
lifts, by the invertible kernel map and a free off-diagonal block. Choose splittings to produce one explicitly. When $a>0$ each attainable permutation permits every third determinant with equal multiplicity, by scaling one kernel coordinate. When $a=0$ all three maps are unique.

On the induced source group the two forced determinants, and the third when unique, are multiplicative characters. Compute generator values by the preceding lifts. Divide the desired values by the values for a cross-representative and use Lemma~\ref{lem:scalar} to impose the constraints on the source group. For a product with $a=0$ use just the product character. For $a>0$ and a product prescription, all realized permutations work and the lift count is divided by $|k|-1$. For three prescriptions with $a>0$ filter the first two characters and divide the lift count by the same factor. Group orders follow from stabilizer chains. The lifted witness can always be corrected by the specified kernel scaling when available. This proves case (V) of Theorem~\ref{thm:tensor}.

\section{Transporting an algebra of slices}\label{sec:word}

Use $A:V\to\Hom(X,Y)$ with comparisons
\[
 h A(v)=A'(fv)g.
\]
The product in trilinear convention is $\det f\,\det g/\det h$. Let $S$ span $V$ and have distinguished member $v_0$, and set
\[
 L=A(v_0),\qquad M_s=L^{-1}A(s),\qquad
 D=k\langle M_s:s\in S\rangle\subseteq\End(X).
\]
Take $L$ invertible. \emph{The assertion holds whenever $X$ is projective as a left $D$-module}, with no semisimplicity requirement on $D$. This includes the semisimple case. Apply the same hypothesis on the target. We use positive slot dimensions throughout. The pins are encoded as in Section~\ref{sec:two}.

First filter the permutation coset on $S$ by the relation kernel of $k^S\to V$ and the distinguished point. This forces $f$. We must impose the existence of $g$ with
\[
 gM_s=M'_{f(s)}g
\]
and then $h=L' g L^{-1}$ is forced. The first step is to impose the induced algebra isomorphism on $D$.

Let $D_i$ be the span of words of length at most $i$, beginning with $kI$. Until stabilization use the surjections
\[
 D_i\oplus (D_i\otimes k^S)\longrightarrow D_{i+1},
 \qquad (x,\textstyle\sum_s y_s\otimes e_s)\longmapsto x+\sum_s y_s M_s.
\]
Compare dimensions and match the kernels of these maps under the current coset. Inductively its group acts linearly on the source $D_i$, with a known movement from source to target for the representative, starting with the identity on constants. Thus the kernel test uses exactly subspace transport under a solvable permutation group with a supplied auxiliary linear representation. After it succeeds, obtain the action on $D_{i+1}$ by the quotient map, for both the representative and the remaining generators. The map agrees with the previous one on the old subspace by the first summand. Include the first surjection after growth stops. This uses at most $1+\dim D$ tests. The final linear isomorphism $\varphi:D\to D'$ sends one to one and intertwines right multiplication by each generator. By induction on words and linearity it is an algebra isomorphism. Conversely each required algebra isomorphism passes all the tests.

It remains to match the two modules after transport by $\varphi$. Write $J=\operatorname{rad}D$. Apply Proposition~\ref{prop:top} to the two represented modules. This imposes exactly the required additional vector constraints on the two centers. In particular, if the idempotents of the center occur over fields of large degree, no identification of the individual factors is required.

For a successful parameter permutation, recover an invertible intertwiner by the constructive part of Proposition~\ref{prop:top}. This completes the solvable filter.

Every resulting permutation has the same number of lifts, the order of $\End_D(X)^\times$. Compute the algebra by linear equations and apply Lemma~\ref{lem:units}. For its radical of dimension $j$ and semisimple quotient $\prod_i M_{n_i}(k_i)$ this order is
\[
 |k|^j\prod_i|\GL_{n_i}(k_i)|,
\]
since every lift of a unit modulo a nilpotent ideal is a unit. Here $|\GL_d(F)|=\prod_{i=0}^{d-1}(|F|^d-|F|^i)$ by successive independent columns. Finally the determinant product is
\[
 \det f\cdot\frac{\det L}{\det L'}.
\]
Only the character on the permutation quotient given by $\det f$ needs to be filtered. Apply Proposition~\ref{prop:desc} and Lemma~\ref{lem:scalar} as before. This proves the assertion with one prescribed invertible label.

\subsection{Moving the distinguished slice}\label{sec:move}

It suffices in Section~\ref{sec:word} to have \emph{some} invertible slice in the set. Choose one on the source and try every invertible member on the target as its image. Each trial is a separate marked problem. Run all batches in parallel, add their counts and take any successful witness. Counts add because the trials are disjoint on actual maps. This works also for self-comparisons in the marked problems.

The algebra condition is independent of the invertible member chosen. If $A(v_1)=L B$ is invertible, then $B$ belongs to $D$ and $B^{-1}$ belongs to $D$ by Cayley–Hamilton. Thus all normalized generators for $v_1$ lie in $D$, and symmetry gives equality of the algebras. The projective module condition is therefore the same for all trials.

\section{Generating sets of operators}\label{sec:op}

A nonzero intrinsic set of vectors on a slot of an unmarked tensor has to contain every nonzero multiple of each member, by the compensating slot scalars. We give two replacements that avoid this cost. In this section take cubes of positive side $n$. Assume a polynomial size set of distinct operators on a slot is available, matched by conjugation, and generates its full endomorphism algebra as a unital algebra. The set may have colors. As before it may be marked, or intrinsic for the unmarked result.

\emph{Two operator sets.} With such sets on $X,Y$, one batch finds and counts all comparisons with prescribed determinant product.

Take as permutation points the two typed operator sets. Encode the sets for ordinary queries by coordinate algebras as in Section~\ref{sec:two}, with the map to operators expressed by evaluation on the slot. Enforce pins by marking idempotents. Inside a solvable coset impose the algebra isomorphisms on both full endomorphism algebras by the word procedure of Section~\ref{sec:word}. Each resulting map is conjugation by an invertible matrix over $k$, unique up to scalar. For an elementary proof let $E'_{ij}$ be the images of matrix units. For a nonzero $u$ in the image of $E'_{11}$ the vectors $E'_{i1}u$ are independent by applying $E'_{1j}$, and in this basis the images are the usual matrix units. Uniqueness up to scalar follows by commuting with all matrix units.

Let $B=X^*\otimes Y^*$ and let $U$ be the image of $Z\to B$ induced by $T$. Two slot maps $g_X,g_Y$ act on $B$ by the inverse duals. Their projective classes suffice to specify the conjugation on
\[
 \End(B)=\End(X^*)\otimes\End(Y^*).
\]
This is an actual linear action of the remaining permutation group. Indeed take the two previously forced algebra maps, passing to dual slots by transpose on both the source and the target. Match the subspace of endomorphisms with image in $U$. Its joint image is exactly $U$, so this is equivalent to matching $U$ itself by any representatives of the projective maps. It is one subspace constraint, and now the third slot lifts exactly as in Section~\ref{sec:two}.

Each realized permutation has $(|k|-1)^2$ choices of representatives, followed by the same third-slot lift count as before. If the third kernel is nonzero the product is uniformly adjustable. Otherwise rescaling the two representatives by $\alpha,\beta$ forces the third map to be rescaled by $(\alpha\beta)^{-1}$. Thus on a cube the product is independent of representatives and is a character on the induced automorphism group. Use Lemma~\ref{lem:scalar} after evaluating it on arbitrary lifts and on one cross-movement. This proves the assertion.

\emph{One operator set and an invertible line.} In Section~\ref{sec:word} one can instead give such an operator set on the label space $V$ together with a nonempty polynomial size set of distinct lines in $V$ that are matched as a set, with at least one line giving invertible slices. The normalized algebra is generated here using all of $V$ and $X$ must be projective over it. One batch again finds and counts the product-constrained comparisons.

Use the operators and lines as typed permutation points. A line $\ell$ is equivalently encoded by the subspace
\[
 I_\ell=\{u\in\End(V):u\ell=0\}.
\]
Its common kernel recovers the line. For queries mark the direct sum of these subspaces in the product of the line-index coordinate space with $\End(V)$, using the tensor product and the coordinate idempotents. In the solvable filter first force the algebra map for the operators. Then impose this same direct sum by subspace transport. The resulting projective maps carry the indicated lines as prescribed.

Choose the source invertible line and try each invertible target line with that pin, as in Section~\ref{sec:move}. Fix nonzero representatives $v_0,v'_0$ of the two lines. In the pinned problem the projective maps have unique normalized lifts $f_0$ carrying $v_0$ to $v'_0$. The lifts compose when intermediate representatives agree, so they give genuine linear actions on each pinned stabilizer and an explicit movement for the coset representative. Equivalently the action is on the quotient $\End(V)/I_\ell$, identified with $V$ by evaluation at the representative. Use the word construction of Section~\ref{sec:word} with $V$ in place of $k^S$ and $M(v)=L^{-1}A(v)$ in place of the indexed generators. This works by linearity in $v$, using any basis. The rest of the module test is unchanged.

All lifts of a successful permutation have $f=t f_0$ for $t\in k^\times$ and $h=t L' g L^{-1}$. The count per permutation is $(|k|-1)|\End_D(X)^\times|$. Since the side dimensions are equal, the product is exactly $\det f_0\det L/\det L'$, independent of $t$ and of the intertwiner. This proves case (P) and completes Theorem~\ref{thm:tensor}. For example the line set is available if one can use the images of rank-one members of the operator set and at least one such image gives invertible slices.

\subsection{Special-linear scope}

On a cube of side $n$ prime to $|k|-1$, for a product-one witness scale each slot by the unique $n$-th root of its inverse determinant. These scalars have product one, so the tensor comparison is unchanged and all three determinants become one. For unmarked tensors with intrinsic data this proves the stated special-linear decision. For marks supplied only as extra restrictions, a scalar adjustment need not preserve vector marks. In that case the product decision concerns those restrictions and does not automatically give the special-linear decision.

Every reduction here requires a polynomial size permutation domain with the indicated linear filter. A list of lines alone generally cannot be substituted for a list of vectors by choosing representatives. When all vectors on the lines can be listed in polynomial size, their union can serve as the spanning set if it spans and is intrinsic. Prime side alone gives none of these structures.

\section{Joint determinant counts}\label{sec:joint}

For deciding feasibility and counting comparisons we can go further. Let the dimensions of the trilinear slots be $n_1,n_2,n_3>0$. For (L) and (P) we still require square slices, so the dimensions there are $(\dim V,\dim X,\dim X)$. Write $\delta(g)\in(k^\times)^3$ for the tuple of slot determinants. An integer matrix $B=(b_{ij})$ defines the character list
\[
              B[z]_i=\prod_{j=1}^3 z_j^{b_{ij}}.
\]
We use the same notation with other numbers of columns. Composition of these maps corresponds to matrix multiplication. An empty list has the unique empty output.

\begin{thm}\label{thm:joint}
Under the orbit correspondence hypothesis, in all four settings of Theorem~\ref{thm:tensor} one batch suffices to count comparisons satisfying
\[
                         B[\delta(g)]=u
\]
for any polynomial size list of monomial equations with signed binary exponents and specified nonzero right sides. In (O) and (P) the cube restriction is unnecessary for this conclusion. The batch is independent of $B$ and $u$. The time after the answers arrive is polynomial in the joint bit length, uniformly in $\log q$.
\end{thm}

This includes simultaneous special-linear decision by setting $B=I_3$ and $u=(1,1,1)$. The theorem concerns decision and counting. The distinction from the earlier search statement is that deciding whether an element is a power in $k^\times$ need not provide a particular root by the operations in our proof.

\subsection{Determinants of the units of an algebra}

We first refine Lemma~\ref{lem:units} in the specific representation of an algebra. Let $A$ act faithfully and unitally on $X$. Set $J=\rad A$ and $E=Z(A/J)$. For each abstract field component $F_\nu$ of $E$ let $a_\nu$ be the size of its corresponding matrix algebra. Let $r_{\nu,j}$ be the rank on that field component of the $E$-module
\[
                     M_j=J^jX/J^{j+1}X.
\]
Retain all nonzero layers and use zero as the rank of an absent component. Define
\[
                   c_\nu=\sum_j r_{\nu,j}/a_\nu .
\]
These summands are integers, since the simple module over the corresponding matrix algebra has dimension $a_\nu$ over its center. Define
\[
            M=q-1,\qquad d=\gcd(M,c_1,\ldots,c_s).
\]

\begin{lem}\label{lem:unitimage}
The image of $A^\times$ under the determinant on $X$ is $(k^\times)^d$. The exponent $d$ is deterministically computable in bit-polynomial time without producing the fields $F_\nu$ individually.
\end{lem}
\begin{proof}
On a layer the action factors through $A/J$. Suppose the unit maps to the tuple $(b_\nu)$ in the matrix factors of this quotient. Its determinant on $X$ is the product of the determinants on the layers, by taking a basis adapted to the filtration. Thus
\[
         \det_X b=\prod_\nu
           N_{F_\nu/k}(\det_{F_\nu} b_\nu)^{c_\nu}.
\]
Indeed on each copy of a simple module, restriction of scalars replaces the determinant by its field norm. This can be seen after scalar extension to the algebraic closure, where the underlying $k$-space splits into the spaces for the separate embeddings and the matrices are the conjugate matrices.

All tuples of invertible matrices can be chosen independently, by surjectivity of units modulo the radical. Determinants on each matrix factor cover all nonzero elements by diagonal matrices. Norms of finite fields are surjective, by the cyclicity of the multiplicative groups and the formula for the norm as a geometric-sum power \cite{LN}. The image is consequently the product of the indicated power subgroups, giving the claimed gcd.

For computation apply Lemma~\ref{lem:ranks} to $A/J$ over $E$ and to each $M_j$. Refine the partitions by multiplying their central idempotents and discarding zeros after every step. At most $\dim_k E$ parts survive at any step. On each final part all the ranks in the formula for $c_\nu$ agree, and $a_\nu$ is the positive square root of the rank of the algebra on that part. Thus one value from each part suffices for the gcd. This proves the time bound without computing a multiplication generator for any field.
\end{proof}

\begin{ex}
Let $R=k[t]/(t^l)$, take $X=R^a$ and let $A=M_a(R)$ act naturally. Each of the $l$ layers is a single simple module for $M_a(k)$. The determinant image is $(k^\times)^{\gcd(l,q-1)}$. In particular the multiplicity in the whole filtration matters. Retaining only the top would predict every determinant, which need not be correct.
\end{ex}

\subsection{An abelian quotient of a permutation coset}

For one of the comparison problems, include an anchor pin if one was used in Sections~\ref{sec:word}--\ref{sec:op}. Suppose the induced permutation answer is $aH$, with source group $H$. Let $K$ be the kernel of the permutation action on the \emph{actual} source automorphisms. Choose any lift $g_a$ of $a$ and any lifts of the generators of $H$. Suppose that we know $|K|$ and an integer matrix $R$ with three rows such that
\[
            \delta(K)=R[(k^\times)^t],
\]
where $t$ is the number of columns. We do not need a generating list for $K$ itself.

\begin{lem}\label{lem:fiber}
Under these assumptions the required count can be computed in polynomial time from the permutation answer and the indicated lift data.
\end{lem}
\begin{proof}
Let $s$ be the number of rows of $B$ and put $A_0=BR$. Denote by $I$ the image of $A_0$ on $(k^\times)^t$. Every realized permutation has $|K|$ lifts, forming a principal homogeneous space for $K$ by right composition. Their $B$-values comprise a coset of $I$, each occurring $|K|/|I|$ times. We need to test membership in that coset before counting its fibers.

Compute a Smith decomposition
\[
                   U A_0 W=\operatorname{diag}(d_1,\ldots,d_l,0,\ldots)
\]
with a rectangular diagonal and positive nonzero entries first. Here $U,W$ are unimodular. The polynomial bit bounds for the transformations are part of the integer normal form algorithm \cite{KB}. Equivalently one can pad to square format with zero rows and columns and require the corresponding additional target coordinates to be one. Empty dimensions are interpreted directly.

Put $e_i=\gcd(d_i,M)$ for $i\le l$, and $e_i=M$ for the remaining rows. In row coordinates after $U$ the image $I$ is the direct product of the $e_i$th powers in $k^\times$. In particular
\[
            |I|=\prod_{i=1}^s M/e_i,\qquad
            \Psi(v)_i=U[v]_i^{M/e_i}
\]
defines a homomorphism $\Psi$ with kernel exactly $I$. This follows from the elementary power maps of a cyclic group of order $M$, including the case $M=1$. The unimodular change of columns does not change the image because it is an automorphism of the domain.

For $h\in H$ define
\[
               \chi(h)=\Psi(B[\delta(\tilde h)])
\]
using any lift $\tilde h$. Two choices differ by an element of $K$, so their values agree. Since products of lifts are lifts of products, $\chi$ is a homomorphism even though the choices of lifts need not respect multiplication. Compute its values on generators by the supplied lifts. The permissible $h$ are exactly those with
\[
             \chi(h)=\Psi(u)\,\Psi(B[\delta(g_a)])^{-1}.
\]
Use Lemma~\ref{lem:scalar} on the actual permutation group $H$, which may be nonsolvable. If the resulting coset has size $v$, the answer is
\[
                             v\,|K|/|I|.
\]
All exponents can be reduced modulo $M$ for evaluation. Integer matrix arithmetic, field powering and permutation group order calculations have polynomial bit length. No actual lift of a prescribed element of $I$ is required.
\end{proof}

\subsection{The four determinant images}

\begin{proof}[Proof of Theorem~\ref{thm:joint}]
Use the same batches and the same filtering as before, prior to imposing any determinant character. Nothing in forming the permutation answer for (O) or (P) needed equal sides. The only place equal sides entered was cancellation of the scalar contributions to the product. We now obtain the images of the kernels without using that cancellation.

\smallskip
\noindent\emph{Case (V).}
A permutation fixing both vector sets pointwise fixes the first two slots. With $a$ the dimension of the third-slot radical and $r=n_3-a$, the remaining choices are a kernel basis change and a free block as in Section~\ref{sec:two}. Thus
\[
      |K|=|\GL_a(k)|\,q^{ar},\qquad
      \delta(K)=\{(1,1,z):z\in L_a\},
\]
where $L_0=\{1\}$ and $L_a=k^\times$ for $a>0$. Use no column for the trivial image and the third unit column otherwise.

\smallskip
\noindent\emph{Case (O).}
The first two maps commute with the full matrix algebras, so are $\alpha I,\beta I$. On the third quotient by its radical the action is $(\alpha\beta)^{-1}I$. In the same notation,
\[
 \begin{split}
      |K|&=M^2|\GL_a(k)|q^{ar},\\
      \delta(K)&=\{(\alpha^{n_1},\beta^{n_2},
                  (\alpha\beta)^{-r}z):
             \alpha,\beta\in k^\times,\ z\in L_a\}.
 \end{split}
\]
The independent choices of basis change on the radical and the free block prove that all these values occur. The columns of $R$ are $(n_1,0,-r)^t$, $(0,n_2,-r)^t$ and, only when $a>0$, $(0,0,1)^t$.

\smallskip
\noindent\emph{Case (L).}
Keep the chosen source label fixed in the self problem. Put $A=\End_D(X)$ and compute $d$ by Lemma~\ref{lem:unitimage} for this algebra acting on $X$. In the permutation kernel $f=1$, $g\in A^\times$ and $h=L g L^{-1}$. Consequently
\[
                  |K|=|A^\times|,\qquad
             \delta(K)=\{(1,z^d,z^{-d}):z\in k^\times\}.
\]
The inverse in the last coordinate comes from the dual slot, so the single column is $(0,d,-d)^t$.

\smallskip
\noindent\emph{Case (P).}
With the distinguished line fixed, a kernel member has $f=t I$ for some $t\in k^\times$. Here $g\in A^\times$ and $h=t L g L^{-1}$. These equations are also sufficient by substitution in the normalized pencil. Thus
\[
 \begin{split}
           |K| &= M |A^\times|,\\
           \delta(K)&=\{(t^{n_1}, z^d,t^{-n_2}z^{-d}):
                                     t,z\in k^\times\}.
 \end{split}
\]
Use the two columns $(n_1,0,-n_2)^t$ and $(0,d,-d)^t$.

In each case the lift of each generator and of the chosen coset representative can be obtained as in the previous sections. In the one-label and one-line cases the counts for the different images of the anchor are disjoint on actual comparisons, so one adds the answers. An empty permutation coset contributes zero. The field-uniform computation of $|A^\times|$ is Lemma~\ref{lem:units}. Applying Lemma~\ref{lem:fiber} completes the proof.
\end{proof}

\subsection{What can be asked after the batch}

The information obtained before imposing $B$ consists of permutation groups, one representative in each successful trial, determinant tuples of chosen lifts, kernel orders and exponent matrices. This is a polynomial length description of the answer to an entire family of counting questions. It need not list the possible determinant triples. In particular one can ask separately for all-one determinants, a prescribed product, and equality of two determinants on a single comparison, each time using the same description.

\begin{ex}[Unequal sides]
In (O) with zero third radical, take dimensions $(r,s,t)$ and ask for a product. The two exponents in the kernel image are $r-t$ and $s-t$. Each realized permutation has $M^2$ lifts. If
\[
                  e=\gcd(M,r-t,s-t),
\]
the number attaining a prescribed product for that permutation is either zero or $Me$. On cubes $e=M$ and the test is constant on the entire fiber. At the other extreme $e=1$ means that the product can be chosen arbitrarily in every fiber. This computation would give the wrong answer if the exponent on the third slot were taken with positive sign.
\end{ex}

The simultaneous equations can also test determinant restrictions for a direct sum of independent marked instances when mixing of their slots is prohibited. Take the direct product of the computed permutation groups on the disjoint union of their domains. For one fixed trial on each side the kernel exponent matrix is block diagonal. Lemma~\ref{lem:fiber} uses only the homomorphism from the full kernel to the product of unit groups and works with any number of columns and rows. If each input has one trial, the combined calculation is polynomial even for a variable number of inputs. With several anchor choices on each input a literal enumeration of combinations can be exponential. The argument for one input does not justify that enumeration for a varying list.

\section{An alternative descent}\label{sec:direct}

This section and the next give a second route to Lemma~\ref{lem:sol}. The running time here is polynomial in the input bit length and the value of the characteristic $p$. The distinction matters if $p$ is large. We include this argument to give a proof of the group computations needed after the orbit correspondence step in small characteristic, without a general algorithm for matrix group membership. The only group representation in which we do membership tests will be the faithful permutation representation.

We build on the approach of Luks \cite[Sec.~6]{Luks92}. The two issues in obtaining balanced recursion are the size of a projective image when a decomposition cannot be found, and the degrees of splitting fields used to form a subdivision. A uniform list of all roots of unity for the exponent of a permutation group could be prohibitively long. We give an explicit choice of the extension retained by each recursive call.

\subsection{Polynomial bounds for the branching groups}

We need the following standard kinds of order estimates. For sharper results see P\'alfy \cite{Palfy} on primitive permutation groups and Wolf \cite{Wolf} on solvable linear groups. The coarse versions below suffice, and we include their proofs to fix the uniformity in the primes.

\begin{lem}\label{lem:bounds}
There are absolute constants $a,c$ with the following properties.
\begin{enumerate}
\item Every solvable completely reducible subgroup of $\GL_d(\F_r)$ for a prime $r$ has order at most $r^{ad}$.
\item A solvable primitive permutation group of degree $b\ge2$ has order at most $b^c$.
\end{enumerate}
\end{lem}
\begin{proof}
We first establish a weaker estimate $C^{b-1}$ for \emph{all} solvable permutation groups of degree $b\ge1$, with $C$ absolute. A primitive solvable group has a nontrivial minimal normal subgroup which is elementary abelian. Indeed its derived subgroup is characteristic and solvability forces this derived subgroup to be trivial. Primary components and prime torsion are characteristic as well. The subgroup is transitive because its orbits are blocks. An abelian transitive permutation group is regular since any point stabilizer fixes every point. Thus $b=r^j$ and we may identify the underlying set with $\F_r^j$.

A point stabilizer acts on this regular subgroup by conjugation. Its action is faithful since commuting with all translations and fixing the origin forces the identity. It is irreducible since cosets of a proper nonzero invariant subspace would give blocks. In particular the group order is bounded by
\[
                  b\,r^{j^2}\le b^{1+\log_2 b}.
\]
This is at most $C^{b-1}$ for a sufficiently large constant. For a transitive imprimitive group with $s$ blocks of size $v$, apply induction on the block set and on each factor of the block kernel, obtaining $C^{s-1} C^{s(v-1)}=C^{b-1}$. For an intransitive group multiply the bounds over its orbits. This proves the preliminary estimate.

Now suppose $D\le\GL_d(\F_r)$ is solvable and irreducible. First assume it is linearly primitive, meaning that no direct sum of more than one nonzero proper subspace is permuted by $D$. Choose a maximal abelian normal subgroup $A$. A normal $r$-subgroup acts trivially since its common fixed space is nonzero and $D$-invariant. To see nonvanishing, count its orbits on vectors modulo $r$, including the zero vector. The number of fixed vectors is divisible by $r$. Thus $A$ has order prime to $r$ and the module restricted to $A$ is semisimple. Its isotypic summands are permuted by $D$, so there is only one. Consequently $\F_r[A]$ is a field $K$ of size $r^f$ with $f\mid d$. In fact this algebra is a product of fields and exactly one component acts nontrivially on the unique type, while the algebra acts faithfully.

The group $D$ normalizes $K$. The subgroup $D_0=C_D(A)$ acts $K$-linearly on dimension $u=d/f$, and has index at most $f$. The $K$-scalar elements of $D_0$ form exactly $A$, by maximality and normality. Moreover every abelian subgroup of $D_0$ normal in $D$ lies in $A$ by taking its product with $A$.

Starting with $B=A$, enlarge a normal subgroup of $D$ in $D_0$ with $[B,B]\le A$ and $Z(B)=A$. If $C_{D_0}(B)$ exceeds $A$, take the last term $T$ of its derived series not contained in $A$. It is normal in $D$ and has commutators in $A$. Its center is abelian normal in $D$ inside $D_0$ and therefore lies in $A$. Replace $B$ by $BT$. The two subgroups commute, and an element of their product centralizing both has its two factors central in their respective groups. The center remains $A$. The enlargement is strict since $B$ meets its centralizer only in $A$.

At termination put $W=B/A$. Conjugation by $B$ makes representatives of distinct elements of $W$ common eigenvectors with distinct weights on $\End_K(K^u)$. Indeed equality of their weights says their quotient centralizes $B$. Common eigenvectors with distinct tuples are independent, by applying an operator minus one of its eigenvalues to a shortest dependence. Hence $|W|\le u^2$.

The image on $W$ has order at most $|W|^{\log_2|W|}$ by taking a generating set of size at most $\log_2|W|$. The kernel in $D_0$ multiplies each member of $B$ by a scalar given by a homomorphism $W\to A$. The group of such homomorphisms has order at most $|W|$ since $W$ is abelian and $A$ cyclic. The kernel of this further action is $C_{D_0}(B)=A$. Therefore
\[
            |D|\le f r^f |W|^{1+\log_2|W|}\le r^{a_0d}
\]
for an absolute $a_0$, using $(\log(2u))^2=O(u)$. This includes the case $W=1$.

In a general irreducible group choose a decomposition into permuted summands of minimum positive summand dimension. The group is transitive on them and each summand stabilizer acts irreducibly and primitively on that summand. Otherwise translating a proper invariant subspace or a permuted decomposition of the summand would contradict irreducibility or minimality respectively. The kernel embeds in the product of these primitive images. The action on summands has order at most $C^{d-1}$. This proves the first bound for irreducible groups after increasing the constant, and the product over simple summands proves it for completely reducible groups.

Return now to the primitive permutation action with $b=r^j$. Its point stabilizer embeds as an irreducible solvable group on $\F_r^j$, so the group has order at most $b r^{aj}=b^{a+1}$. This proves the second assertion.
\end{proof}

\subsection{Operations in the faithful group}

All normal closures here are computed by adjoining missing conjugates under generators and their inverses, using permutation membership. Each strict enlargement at least doubles the order, so there are at most $\log_2(m!)$ of them. Derived subgroups are found by normal closure of the commutators of generators, since the resulting quotient is abelian. For a subgroup specified through a matrix image we keep permutation lifts generating a subgroup onto that image. We only need surjectivity for forming derived images and conjugates. When computing preimages of kernels, we start from the full preimage or explicitly include the original action kernel.

For any polynomial size auxiliary image with effective multiplication and equality we enumerate by generators with lifts, and compute the kernel by Schreier generators. Another frequent operation is the kernel of an action on a polynomial size set, whose image may have very large order. Here we use pointwise stabilization in a joint permutation representation as in Section~\ref{sec:batch}.

\section{Computing the subdivision}\label{sec:alt}

Write $D$ for the image of the current group under the linear part on $V=E^n$, with $n>0$. Generate the unital matrix algebra by span and multiplication, compute its radical $J$, and use the flag $J^iV$. Use Lemma~\ref{lem:rad}. On each semisimple layer split the center of the acting algebra into its field factors. In a product of finite fields the subalgebra fixed by $x\mapsto x^p$ is a product of prime fields. Find it by prime-field linear equations and split at the $p$ possible values of a nonscalar fixed element, repeating on each factor. The primitive central idempotents split the layer into isotypic summands. Any proper flag obtained this way suffices for Section~\ref{sec:cost}.

If only one factor remains, the acting algebra is a simple matrix algebra over a finite field of degree $f$ over $E$, by semisimplicity and the finite division ring theorem. If $f>1$, extend scalars by that very center and split again. The $f$ conjugate summands have equal dimension $n/f$, since the $|E|$-power Frobenius permutes them transitively. Use these as ordered layers. For $f=1$ the module is absolutely isotypic.

\begin{lem}
In the absolutely isotypic case one can either produce a nonscalar abelian normal subgroup of $D$ or bound and enumerate its projective image in size $n^{O(1)}$.
\end{lem}
\begin{proof}

Here nonscalar means containing a nonscalar element. For a subgroup $T$ with scalar commutators, the tuples of commutators against its generators define a homomorphism with kernel $Z(T)$. There are at most $n^2$ tuples, since representatives with distinct tuples are nonzero simultaneous eigenvectors with distinct weights in the conjugation action on $\End(V)$. Thus the center can be computed with lifts.

Start with $B=1$, normal in $D$, with scalar commutators and scalar center. Enumerate $W=B/Z(B)$ by multiplying modulo scalar matrices. Its size is at most $n^2$ by the tuple argument. Compute $C=C_D(B)$ by first taking the kernel on the permutation set $W$. Elements of this kernel act on $B$ by multiplying its elements by scalars depending homomorphically on $W$. There are at most $|W|$ such homomorphisms into the cyclic scalar group. Thus a second small image computation gives $C$ exactly.

If $C$ is nonscalar, take its last nonscalar derived term $T$. Derived terms are obtained by normal closure of generator commutators in the preceding group, with all computations on lifts. Solvability and the permutation group order bound ensure polynomially many steps. Then $T$ is normal in $D$ with scalar commutators. Return $Z(T)$ if nonscalar. Otherwise replace $B$ by $BT$. The factors commute, so the center of the product is the product of their centers. The projective order increases strictly since a member of $T$ projectively in $B$ would be scalar by centralizing $B$. Repeat until $C$ is scalar.

The commutator pairing on $W$ is alternating, nondegenerate and $D$-invariant. Any nonzero invariant isotropic subgroup lifts to a nonscalar abelian normal subgroup. In a primary component of exponent $r^j$, $j\ge2$, take $r^{\lceil j/2\rceil}$ times the component. Otherwise each component $P$ is elementary abelian, with a nondegenerate alternating form over $\F_r$ since distinct primary components pair trivially. These conversions can use the explicit table of $W$ and the at most $n^2$ powers of a generator of the pairing values on a component.

Compute the radical $I$ of the algebra of the induced conjugation action on $P$. If $IP\ne0$ take the last nonzero $U=I^jP$ with $j>0$. Then $U\cap U^\perp\ne0$. Otherwise the invariant decomposition $P=U\oplus U^\perp$ gives $I^jU=0$ and $I^jU^\perp\subseteq U^\perp$, contradicting $I^jP=U$. Return the inverse image of this intersection.

If all components are completely reducible, the image on $W$ has order at most $|W|^a$ by Lemma~\ref{lem:bounds}, applied on each component over its prime field. The kernel on $W$ has index over $C$ at most $|W|$ by the same scalar homomorphism argument. Since $C$ is scalar, the entire projective image has order at most $|W|^{a+1}$. Enumerate it using equality modulo scalars. \end{proof}

\subsection{Descent of a subdivision}\label{sec:subd}

Let $A$ be the nonscalar abelian normal subgroup. Its $p$-part acts trivially, since a normal $p$-subgroup has fixed vectors on a nonzero simple module and its fixed space is invariant. Thus over an algebraic closure $A$ has a simultaneous weight decomposition. The weights form a transitive $D$-set of size $2\le t\le n$. Indeed on a simple copy each orbit sum is invariant, and all copies have the same weights.

Let $\sigma$ be the $|E|$-power Frobenius. It commutes on this set with $D$, so all its cycles have the same length $f\le t$. To find the weights, the commutative algebra $E[A]$ is a product of fields, with one factor per Frobenius orbit. This follows also by extending to the algebraic closure, where it is the full diagonal algebra on the distinct weights by separation of points. Split as in Section~\ref{sec:alt}, use any one factor as an extension of degree $f$, and split there again. The images of the resulting primitive idempotents give all weight spaces, including their permutations by $\sigma$ and $D$.

Choose a primitive quotient on $b\ge2$ blocks of the \emph{joint} permutation group generated by $\sigma$ and $D$. For example identify a pair of points, close the equivalence under generators, and if this leaves several classes pass to the action on the classes. Repeat until every distinct pair generates the universal equivalence. The final action is primitive and solvable, hence of order at most $b^c$ for an absolute $c$ by Lemma~\ref{lem:bounds}. The original group has index at most $b^c$ over the subgroup fixing the blocks. The sums on these blocks have equal dimension $n/b$.

The permutation of the blocks by $\sigma$ still centralizes a transitive group. Its order is the common cycle length $e\le b$, dividing $f$. Each block sum is therefore defined over the subextension of degree $e$, since its unique reduced echelon basis is fixed by $\sigma^e$. Obtain that subfield by linear equations and carry the block sums and the induced linear data down to it. The degree $f$ was only needed temporarily. This is essential even if many weight spaces were joined into just two blocks.

\subsection{Small projective image}\label{sec:proj}

Enumerate the cosets of the kernel $H$ of the projective action. For subspaces its linear action by scalars fixes everything. For an affine vector pair apply a representative first and solve the remaining problem in $H$. Write its action as $v\mapsto\lambda(h)v+d(h)$.

Find $K=\ker\lambda$ by Lemma~\ref{lem:scalar}. Its translation image $R$ is the prime-field span of the displacements of the generators. Keep basis lifts. The kernel of displacement in $K$ is normally generated there by the discrepancies of the generators with products of the basis lifts, the commutators of basis lifts and their $p$-th powers. Indeed the quotient is elementary abelian on at most $\dim_{\F_p} R$ generators and maps onto $R$. This gives lifts of arbitrary translations in $R$ and their full kernel.

If all actions are translations this suffices. Otherwise let $L$ be the field generated by the multipliers over the prime field. The subspace $R$ is closed under these multipliers by conjugation and hence is an $L$-space. Choose an element with multiplier $\alpha\ne1$ and displacement $d$, and put $z=d/(1-\alpha)$. Modulo $R$ this element has a unique fixed point $z+R$, as $1-\alpha$ is invertible in $L$. The action of $H$ on the quotient is abelian, so this point is common to $H$.

To carry $x$ to $y$, solve
\[
 \lambda(x-z)=y-z\pmod R,\qquad \lambda\in L.
\]
If $x-z$ lies outside $R$ there is at most one solution by the field property. Find it by prime-field linear equations, check nonzero membership in the multiplier image and lift by Lemma~\ref{lem:scalar}. Otherwise it suffices that $y-z\in R$, and all multipliers are allowed. Correct any lift by a translation to obtain the exact image. For the point stabilizer, outside the fixed coset only multiplier one works. Inside, correct generators of $H$ to fix the point by translations. In either case add the zero-displacement kernel in $K$. This gives the full stabilizer since its quotient by that kernel is the allowed multiplier group.

\subsection{Transport through a flag and cost}\label{sec:cost}

For the block case of Section~\ref{sec:subd} enumerate cosets of the block-fixing subgroup and apply a representative first. Process the ordered summands as a flag for that subgroup. The same flag rule applies directly to the splits in Section~\ref{sec:alt}. Scalar extension preserves the equality test on the original data and never enlarges the acting permutation group.

Start at the top quotient. Once the earlier projections have been matched, carry the pending source data by the movement already obtained and continue inside the whole stabilizer of the matched target. At the next step choose a linear splitting with new kernel layer $B$. For vectors the lifts of the matched vector form an affine space modeled on $B$, so make an affine vector call there. For subspaces the current ambient action has form $(x,y)\mapsto(a x,b y+c x)$. The projected subspace $U$ is already fixed. First match the intersection with $B$ by a subspace call and call this intersection $L$. The remaining subspace data are exactly a map $f:U\to B/L$ specifying the graph modulo $L$. Its transformation is
\[
 f\longmapsto(\bar b f+\bar c)a^{-1}.
\]
This is an affine vector call. Passing to the full stabilizer after each step keeps all possible extensions.

Whenever several cosets succeed with movements $u_i$ and the common target stabilizer inside the subgroup is $S$, the full target stabilizer is generated by $S$ and $u_i u_1^{-1}$. Indeed the solutions in each branch are precisely $S u_i$. Conjugate to get the source stabilizer. This also explains how to process ordered lists, one constraint at a time.

For vectors a proper flag gives children of positive dimensions summing to $n$ after omitting trivial calls. A block split gives at most $b^{c+1}$ children of dimension $n/b$. Thus $n^h$ bounds the positive-dimensional call count by induction for an integer $h\ge c+3$, $h\ge2$. The same holds for subspace children of subspace calls. Each such call adds only polynomially many vector procedures in dimension at most the square of its input dimension. Vector procedures never generate subspace calls.

Along a path of either kind the field degree increases only by a factor at most the ratio of parent to child dimensions. Use the descended field in Section~\ref{sec:subd} and the equal summands in Section~\ref{sec:alt}. After a child finishes keep its answer as permutations, so sibling calls start over the same parent field. A path can change from subspaces to vectors only once, at polynomial dimension. Temporary splitting fields also have polynomial relative degree. Use multiplication tables over the prime field throughout, so all field descriptions have polynomial length. Permutation generating sets can be reduced after every operation. This proves Lemma~\ref{lem:sol} with the announced polynomial dependence on $p$.

\section{Scope of the reductions}

The two independent resources in the proof can be separated precisely. With a supplied solvable coset on the attached set, the filtering problems and the fiber calculations use neither decision queries nor orbit correspondence. For unrestricted induced permutation groups we use the external proposition to find a solvable coset containing a solution of a promised nonempty problem. The original decision oracle supplies that promise. The solvable filter has to enforce the whole object, even if all available tuple answers agree with a candidate permutation.

For codes the ambient permutation representation is already available. In case (V) one has to retain dependencies in two spanning lists and the image of a third slot. In cases (L) and (P) the representations on a sequence of word spaces are only defined after passing to subgroups. In case (O) premature linear lifting would require compatible choices of matrix representatives of projective actions. The endomorphism constraint instead allows those choices to be made after the filtering.

The polynomial field dependence in Lemma~\ref{lem:sol} uses Luks's solvable matrix group theorem, whose paper describes the stabilizer algorithms in outline. For bounded characteristic the last two sections give the alternative in full. The orbit correspondence hypothesis is common to both routes. An improvement in its arity $b$ would immediately replace the exponent $2b+5$ for a single descent. In contrast, a procedure that only verifies a proposed orbit correspondence without producing a representative in a tractable coset would require a different reconstruction argument.

\end{document}